\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=blue,linkcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\1}{\mathbf 1}
\title{A classification of uniquely diamond-saturated graphs}
\author{Daniel Cahill}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We prove Conjecture~1.1 of Li, Xu, Gerbner and Liu: a finite simple graph on at least four vertices is uniquely diamond-saturated if and only if it is strongly regular with parameters $(n,k,0,2)$ or it is a triangle with one pendant edge. The key is an integer matrix-square identity obtained by giving triangle edges twice their ordinary weight and adding an identity matrix. Commuting this modified adjacency matrix with its square forces stringent degree relations across triangles and excludes every graph with two or more triangles. A complete Lean~4 verification includes the original cardinalities of noninduced diamond copies.
\end{abstract}

\section{Statement and local structure}
A diamond is the graph $K_4$ with one edge deleted, denoted $C_4^+$ by Li, Xu, Gerbner and Liu \cite{li}. A copy means a subgraph, not necessarily induced, and is counted once by its chosen vertex and edge sets. A graph $G$ is uniquely diamond-saturated if it is diamond-free and adding any missing edge creates exactly one diamond. The authors established the triangle-free sector and the converse, obtained an order bound in terms of the number of triangles, and settled the cases of up to four triangles. Their Conjecture~1.1 asks for the following unrestricted classification.

\begin{theorem}\label{main}
Let $G$ be a finite simple undirected graph of order $n\ge4$. Then $G$ is uniquely diamond-saturated if and only if one of the following holds:
\begin{enumerate}
\item $G$ is strongly regular with parameters $(n,k,0,2)$, where $0<k<n-1$;
\item $G$ is the paw: a triangle with one pendant edge.
\end{enumerate}
\end{theorem}

Let $G$ be uniquely diamond-saturated. Write $u\sim v$ for adjacency, let $d_u$ be its degree, and write $c_{uv}=|N(u)\cap N(v)|$. Define the relation $u\mathrel{\tau}v$ to mean that $u,v$ are joined by a triangle edge. Let $A$ be the set of vertices in triangles, and $B=V(G)\setminus A$.

We record the local rules explicitly; related versions are in \cite[Lemmas~2.1--2.3]{li}. In a diamond-free graph an adjacent pair has at most one common neighbor. Thus its triangles cannot share an edge. If two triangles meet at a single vertex $x$, write them as $xab$ and $xcd$. There is no edge $ac$ (otherwise $xa$ lies in two triangles). Adding $ac$ produces distinct diamonds with central edges $xa$ and $xc$, a contradiction. Therefore all triangles are pairwise vertex-disjoint. An outside vertex has at most one neighbor in any specified triangle, since two such neighbors together with that vertex would form an intersecting triangle.

There is at most one edge between distinct triangles. Indeed, two crossing edges cannot share an endpoint by the preceding rule. If there are crossing edges $xy$ and $x'y'$, with $x,x'$ in one triangle and $y,y'$ in the other, then $xy'$ is absent. Adding it gives two diamonds with central edges $xx'$ and $yy'$, respectively, a contradiction. In particular, if $xy$ is an edge between triangles, the only attachment between those triangles is at $x,y$.

For arbitrary vertices define
\[
 \ell_{uv}=\1\{\exists w:\;u\sim w,\; w\mathrel{\tau}v\}.
\]
If $u\ne v$ there is at most one such $w$: two distinct witnesses are the two other vertices of the triangle containing $v$, and their two common neighbors $u,v$ force $u=v$ by diamond-freeness. If $u\sim v$, the relation is equivalent to $u\mathrel{\tau}v$.

For $u\ne v$ nonadjacent, we have
\begin{equation}\label{local}
 c_{uv}+\ell_{uv}+\ell_{vu}=2.
\end{equation}
To see this, every diamond created by adding $uv$ must use that edge. If it is the central edge (joining the two degree-three vertices of a diamond), each choice of two common neighbors gives a distinct copy. If it is a page edge, a preexisting triangle supplies the central edge and one of the degree-two vertices, and the other endpoint of $uv$ attaches to exactly one vertex of that triangle. The possible page copies are exactly the two directed attachment tests defining $\ell_{uv}$ and $\ell_{vu}$. Distinct central edges or distinct page pairs represent distinct copies. An attachment implies at least one common neighbor. Uniqueness therefore allows precisely either two common neighbors and no attachment, or one common neighbor and precisely one attachment. This gives \eqref{local}; in particular every distinct pair is adjacent or has a common neighbor. These rules also apply when there are no triangles.

\section{A weighted matrix identity}
Let $M$ be the usual adjacency matrix, $T$ the adjacency matrix restricted to triangle edges, $P$ the diagonal projection onto $A$, $D=\operatorname{diag}(d_u)$, and $J$ the all-ones matrix. All matrices here have integer entries. Put
\[
 K=T+P,\qquad L=M+T+I.
\]
The matrix $K$ consists of $3\times3$ all-ones blocks on triangles and zero elsewhere. As those triangles are disjoint, $T^2=T+2P$. From the common-neighbor counts and \eqref{local},
\begin{equation}\label{mixed}
 M^2+MT+TM=2(J-I-M)+3T+D+4P.
\end{equation}
In detail, for off-diagonal nonadjacent pairs the entry is exactly \eqref{local}; for adjacent pairs it is three if the pair is a triangle edge and zero otherwise. The diagonal is $d_u+4P_{uu}$, as $MT$ and $TM$ each give two there for a triangle vertex and zero otherwise. Expanding $(M+T+I)^2$ gives the key identity
\begin{equation}\label{square}
 \boxed{L^2=2J-I+D+6K.}
\end{equation}
The use of adjacency-matrix walk identities has a classical precedent in the friendship theorem \cite{ers}; an algebraic approach to unique saturation was also used by Cooper, Lenz, LeSaulnier, Wenger and West for the \emph{ordinary four-cycle} \cite{cooper}, obtaining cubic identities for the usual adjacency matrix. The present identity concerns the different forbidden graph $K_4-e$ and uses an explicit triangle weighting.

Let $q_u=\sum_w L_{uw}=d_u+1+2P_{uu}$, and write $h_{uv}=(LK)_{uv}$. By symmetry, $(KL)_{uv}=h_{vu}$. Commuting $L$ with its own square in \eqref{square} gives
\begin{equation}\label{comm}
 L_{uv}(d_v-d_u)+2(q_u-q_v)+6(h_{uv}-h_{vu})=0.
\end{equation}
If $v\in B$ then $h_{uv}=0$. If $u,v$ do not belong to the same triangle and $v\in A$, then $h_{uv}$ equals one if $u$ has a neighbor in the triangle of $v$, and zero otherwise. This follows directly by summing $L_{uw}$ over that triangle: there is at most one possible crossing edge, and its weight is one. Also $L_{uv}$ is the ordinary adjacency indicator for distinct vertices not in the same triangle.

\section{Degree consequences}
For any distinct $u,v\in B$, equation \eqref{comm} becomes
\[
 (2-L_{uv})(d_u-d_v)=0.
\]
Since $L_{uv}$ is zero or one, all vertices of $B$ have the same ordinary degree if $B$ is nonempty. Call it $t$.

Fix $u\in B$ and a triangle $S$. If $u$ sees (has a neighbor in) $S$, it is adjacent to a unique anchor $v\in S$. Equation \eqref{comm} implies
\begin{equation}\label{outside}
 d_v=t+2,\qquad d_w=t+1\ (w\in S\setminus\{v\}).
\end{equation}
If $u$ misses $S$, the degree of every vertex of $S$ is $t-2$. These follow by substituting $q_u=t+1$ and $q_w=d_w+3$ into \eqref{comm}; the $h$ term is six for a seen triangle and zero for a missed triangle.

If $u,v$ belong to distinct triangles, their degree difference is divisible by three:
\begin{equation}\label{mod}
 d_v-d_u\in 3\mathbb Z .
\end{equation}
Indeed, if they are adjacent, $h_{uv}=h_{vu}=1$ and \eqref{comm} gives equal degrees. If they are nonadjacent, it gives $d_v-d_u=3(h_{uv}-h_{vu})$. In particular, for a crossing edge $xy$ between triangles $S,S'$, the two mates $z\in S'\setminus\{y\}$ have
\begin{equation}\label{low}
 d_z=d_x+3=d_y+3,
\end{equation}
because $xz$ is absent, $x$ sees $S'$, and $z$ misses $S$. Symmetrically both mates of $x$ have degree $d_x+3$. Thus a vertex incident with a crossing edge has degree three smaller than both other vertices of its triangle.

\section{There cannot be two or more triangles}
Suppose first that both $A$ and $B$ are nonempty. Since any two distinct vertices are adjacent or have a common neighbor, some outside vertex $u$ sees a triangle $S$ at its anchor $v$ (if a chosen outside and triangle vertex are not adjacent, use a common neighbor to find a crossing edge). If another triangle $S'$ is seen by $u$, one of the mates of its anchor has degree $t+1$ while $d_v=t+2$. If $S'$ is missed, every vertex in it has degree $t-2$. Either case contradicts \eqref{mod}, by comparing its specified vertex with $v$. Thus $S$ is the only triangle.

Every outside vertex has degree $t$. Applying \eqref{outside} to any such vertex shows that it cannot miss $S$ (the existing degree $t+2$ at $v$ would be $t-2$). It must attach to $v$ itself, since otherwise the degree at $v$ would be $t+1$. Two outside vertices cannot be adjacent, because together with $v$ they would form another triangle. Hence all outside vertices have only the neighbor $v$. Two distinct outside vertices would have precisely one common neighbor and no triangle attachment, contradicting \eqref{local}. Therefore $B$ contains exactly one vertex, and $G$ is the paw.

Suppose next that $B=\varnothing$. The triangles partition $V(G)$, so there are at least two by $n\ge4$. There must be a crossing edge $xy$ between triangles: pick vertices from different triangles, and if they are not adjacent, a common neighbor has an edge crossing at least one of the triangles. By \eqref{low}, both mates of $x$ have degree $d_x+3$. No mate $z$ of $x$ can itself have a crossing edge, for applying the same rule to that edge would yield $d_x=d_z+3$, a contradiction. Since all vertices belong to triangles, the two mates of $x$ consequently have degree exactly two. This yields $d_x=2-3=-1$, impossible. The all-triangle case is excluded.

\section{Triangle-free case and the converse}
It remains to consider $A=\varnothing$. The degree relation for $B$ shows that the graph is regular, say of degree $k$. It has no triangles, so adjacent pairs have no common neighbors, and by \eqref{local} every distinct nonadjacent pair has exactly two. As $n\ge4$ and every pair is adjacent or has a common neighbor, $k>0$; triangle-freeness implies $k<n-1$. Thus it is strongly regular with parameters $(n,k,0,2)$.

Conversely, an $(n,k,0,2)$ strongly regular graph is triangle-free. It is diamond-free. Adding a missing edge creates exactly one central-edge diamond from its two common neighbors, and no page-edge diamond is possible because there is no preexisting triangle. The paw is also diamond-free. Its only missing edges join the pendant vertex to either of the two nonanchor triangle vertices. Adding either gives exactly the diamond graph itself, hence exactly one copy. These converses were already established in \cite{li}; they are included for completeness and the literal biconditional. This proves Theorem~\ref{main}.

\section*{Formal verification and attribution}
\begin{sloppypar}
Author: \href{https://daniel-cahill.drakokorian.chatgpt.site/}{research portfolio}. ORCID: \href{https://orcid.org/0009-0009-0829-9389}{0009-0009-0829-9389}. The research direction and manuscript are attributed to Daniel Cahill, with substantial AI assistance in developing the mathematical proof, manuscript, and Lean~4 formalization. The accompanying archive verifies the entire unrestricted biconditional on arbitrary finite vertex types with at least four vertices (theorem \texttt{Diamond.original\_cardinal}). In the formalization the graph consists of a symmetric, irreflexive adjacency relation; every diamond image is a finite vertex set and a finite symmetric set of ordered pairs representing its selected undirected edges. A central pair and a page pair determine the image, and equality of their images is proved equivalent to equality of those pairs. The finite set of all images is defined literally. Thus unique saturation is zero images in the original graph and exactly one image after addition of each missing edge. The strongly regular parameters and the four-vertex paw are defined explicitly. The local identities, actual integer matrix operations, commutation, both triangle obstructions, and converses are verified; no graph-order enumeration is part of the proof. The Lean proof also makes the degree bound in the triangle-free case explicit using the local common-neighbor rule. Earlier local structure and converse results in \cite{li} and the related matrix methods in \cite{ers,cooper} are credited; no claim of absolute literature coverage is made.
\end{sloppypar}


\begin{thebibliography}{9}
\bibitem{li} Y. Li, K. Xu, D. Gerbner and W. Liu, Uniquely $C_4^+$-saturated graphs, \emph{Discrete Mathematics} 349 (2026), 114874. \href{https://doi.org/10.1016/j.disc.2025.114874}{doi:10.1016/j.disc.2025.114874}; \href{https://arxiv.org/abs/2412.17962}{arXiv:2412.17962}.
\bibitem{cooper} J. Cooper, J. Lenz, T. D. LeSaulnier, P. S. Wenger and D. B. West, Uniquely $C_4$-saturated graphs, \emph{Graphs and Combinatorics} 28 (2012), 189--197; author preprint, 26 January 2010. \url{https://www.math.uic.edu/~lenz/uniqC4.pdf}.
\bibitem{ers} P. Erd\H{o}s, A. R\'enyi and V. T. S\'os, On a problem of graph theory, 1966. \url{https://static.renyi.hu/renyi_cikkek/1966_on_a_problem_of_graph_theory.pdf}.
\end{thebibliography}
\end{document}